\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=0.9in]{geometry}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\let\origunderscore\_
\renewcommand{\_}{\origunderscore\allowbreak}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\e}{\mathbf{e}}
\newcommand{\ad}{\operatorname{ad}}

\newcommand{\en}{\mathrm{end}}
\newcommand{\ald}[2]{[\alpha_{#1}>\alpha_{#2}]}
\begin{document}
\title{The dimension of the space of homomesic combinations of patterns that end in an adjacent pair}
\hypersetup{pdftitle={The dimension of the space of homomesic combinations of patterns that end in an adjacent pair},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 2, 25 December 2026}
\maketitle
\begin{abstract}
Lehmer code rotation adds $1$ to every digit of the Lehmer code of a permutation, modulo the size of that digit. A statistic is homomesic if it has the same average on every orbit. For $k\ge3$ let $H^{*}(k,n)$ be the space of homomesic linear combinations of the counts on $S_n$ of the $k!$ patterns of length $k$ whose last two letters must be adjacent. We prove that for every $k\ge3$ there is an $n_0(k)$ such that $\dim H^{*}(k,n)=k$ for all $n\ge n_0(k)$. The lower bound is known; the upper bound is new and confirms a conjecture from an earlier note. So for large $n$ the space is spanned by the $k$ explicit combinations given there. For classical patterns the corresponding dimension grows exponentially with $k$. The proof determines all limits of homomesic combinations as $n\to\infty$: they are spanned by the constant, the comparison of the last two letters, and the $k-2$ Lehmer digits of the pattern without its next-to-last letter. The theorem is formalized in Lean~4.
\end{abstract}

\section{Introduction}\label{sec:intro}
Write a permutation $\sigma\in S_n$ of $\{0,\dots,n-1\}$ as $\sigma_0\dots\sigma_{n-1}$. Its Lehmer code is $(L_0,\dots,L_{n-1})$ with $L_p(\sigma)=|\{q>p:\sigma_q<\sigma_p\}|$, so $0\le L_p\le n-1-p$, and the digits can be chosen independently. Lehmer code rotation $T$ replaces every $L_p$ by $L_p+1\bmod(n-p)$. A statistic $f\colon S_n\to\C$ is \emph{homomesic} if its average is the same on every orbit of $T$. Problem~4.36 of Elder, Lafreni\`ere, McNicholas, Striker, and Welch~\cite{elder} asks which permutation patterns are homomesic for this map.

For $\alpha\in S_k$ let $[\alpha](\sigma)$ be the number of $k$-tuples of positions $p_0<\dots<p_{k-1}$ on which the letters of $\sigma$ have the relative order $\alpha$, and let $[\alpha]^{*}(\sigma)$ be the number of those with $p_{k-1}=p_{k-2}+1$. The first is the count of a classical pattern, the second the count of the vincular pattern in which the last two letters must be adjacent. For $c\in\C^{S_k}$ put
\[
 F_c=\sum_{\alpha\in S_k}c(\alpha)[\alpha],\qquad F^{*}_c=\sum_{\alpha\in S_k}c(\alpha)[\alpha]^{*},
\]
and let $H(k,n)$ and $H^{*}(k,n)$ be the spaces of all $c$ for which $F_c$, respectively $F_c^{*}$, is homomesic on $S_n$. These spaces are defined by linear equations with rational coefficients, so their dimensions are the same over $\Q$ and over $\C$.

For classical patterns $\dim H(k,n)=\sum_{r\ge0}\binom{k+1-r}{2r}$ for all large $n$~\cite{upper}. For the patterns with an adjacent pair at the end, $\dim H^{*}(k,n)\ge k$ for $n\ge k\ge3$ \cite[Theorem~1]{adj}. Equality was known for $k=3$, $n\ge6$ \cite[Section~6]{prior}, and by computation for $4\le k\le7$ and several $n$; it was conjectured for all $k$ and all large $n$~\cite{adj}. We prove this.

\begin{theorem}\label{thm:main}
For every $k\ge3$ there is an $n_0(k)$ such that $\dim H^{*}(k,n)=k$ for all $n\ge n_0(k)$.
\end{theorem}

The proof uses compactness and gives no value for $n_0(k)$. By \cite[Theorem~2]{adj} there are $k$ explicit linearly independent elements of $H^{*}(k,n)$, so we obtain a complete description.

\begin{corollary}
Let $k\ge3$ and $n\ge n_0(k)$. Then $H^{*}(k,n)$ is spanned by the constant $1$, the function $\ald{k-2}{k-1}$, and the functions $c_0,\dots,c_{k-3}$ of \textup{\cite[(2)]{adj}}.
\end{corollary}

The functions $c_e$ depend on $n$. Their limits are simpler. Let
\[
 \varkappa(\alpha)=\ald{k-2}{k-1},\qquad
 \delta^{*}_i(\alpha)=|\{s>i:\ s\ne k-2,\ \alpha_s<\alpha_i\}|\quad(0\le i\le k-3).
\]
So $\delta_i^{*}(\alpha)$ is the $i$-th Lehmer digit of the pattern $\alpha$ without its next-to-last letter. Let $\mathcal D_k$ be the span of $1$, $\varkappa$, and $\delta^{*}_0,\dots,\delta^{*}_{k-3}$. We prove the following, which implies Theorem~\ref{thm:main}.

\begin{theorem}\label{thm:limits}
Let $k\ge3$, let $u_1,u_2,\dots$ be integers with $u_n\to\infty$, and let $c_n\in H^{*}(k,u_n)$ with $c_n\to c$. Then $c\in\mathcal D_k$.
\end{theorem}

\begin{lemma}\label{lem:compact}
Let $V_n$, $n\ge1$, and $W$ be subspaces of a finite-dimensional complex vector space. Suppose that $W$ contains every limit of a convergent sequence $c_n\in V_{u_n}$ with $u_n\to\infty$. Then $\dim V_n\le\dim W$ for all large $n$. If also $\dim V_n=\dim W$ for all large $n$, then every $w\in W$ is the limit of a sequence $w_n\in V_n$.
\end{lemma}
\begin{proof}
If $\dim V_n>\dim W=d$ for infinitely many $n$, choose $d+1$ orthonormal vectors in each of these $V_n$. A subsequence converges to $d+1$ orthonormal vectors in $W$, a contradiction. For the second claim suppose that the distance from $w$ to $V_n$ does not tend to $0$. Along a subsequence it is bounded below, and orthonormal bases of $V_n$ converge to an orthonormal system in $W$. It has $d$ elements, so it is a basis of $W$, and $w$ is a limit of elements of these $V_n$, a contradiction.
\end{proof}
Theorem~\ref{thm:main} follows from Theorem~\ref{thm:limits}, Lemma~\ref{lem:compact}, $\dim\mathcal D_k\le k$, and the lower bound.

\paragraph{Plan.} Section~\ref{sec:states} describes the limits of Fourier coefficients by operators. Sections~\ref{sec:low} to~\ref{sec:merge} extract from them a condition on merged letters, and Section~\ref{sec:shape} deduces that a limit $c$ has the form
\begin{equation}\label{eq:shape0}
 c=t\varkappa+R\beta+L\beta',
\end{equation}
where $R\beta$ ignores the next-to-last letter and $L\beta'$ ignores the last letter. The remaining conditions are of lower order in $n$ and are not visible in the first limit. Section~\ref{sec:first} uses other characters to show that $\beta+\beta'$ is in the limit space for classical patterns and that $\beta'$ ignores its last letter. Section~\ref{sec:second} uses a second-order perturbation argument to show that $\beta+\beta'$ again has the form~\eqref{eq:shape0}. Section~\ref{sec:swap} combines this with the swap condition of~\cite{upper}.

\paragraph{Notation.} We write $\e(x)=e^{2\pi ix}$ and $\e_a(x)=\e(-ax)$ for $a\in\Z$. The position $p$ of a permutation in $S_n$ is called the \emph{place} $m=n-p$; so the digit at the place $m$ has $m$ values, and larger places are further to the left. The last two letters of a pattern are called $X$ (next-to-last) and $Y$ (last).

\section{Fourier coefficients and states}\label{sec:states}
\subsection{Fourier coefficients}
Let $P=(m_1>\dots>m_r)$ be places and let $\xi_1,\dots,\xi_r$ be nonzero integers. For a function $F$ on $S_n$ let
\[
 \widehat F(\xi;P)=\frac1{n!}\sum_{\sigma\in S_n}F(\sigma)\prod_{i=1}^r\e\Bigl(-\frac{\xi_iL_{n-m_i}(\sigma)}{m_i}\Bigr).
\]
We call $(\xi;P)$ \emph{resonant} if $\sum_i\xi_i/m_i=0$ and $m_i\nmid\xi_i$ for some $i$. Then the product of the characters is invariant under $T$ and has mean $0$, so
\begin{equation}\label{eq:van}
 \widehat F(\xi;P)=0\quad\text{for every homomesic $F$ and every resonant $(\xi;P)$}.
\end{equation}

\subsection{States}
Let $\mathcal C$ be the space of smooth functions $[0,1]\to\C$. A \emph{state} $v$ assigns to every finite sequence $(\chi_1,\dots,\chi_j)$ in $\mathcal C$ a number that is linear in each entry, and is $0$ on all sequences longer than some bound. For $c\in\C^{S_k}$ let $\hat c$ be the state
\[
 \hat c(\chi_1,\dots,\chi_k)=\int_{[0,1]^k}c(w)\prod_{i=1}^k\chi_i(w_i)\,dw,
\]
where $c(w)$ is the value of $c$ at the relative order of $w_1,\dots,w_k$, and $\hat c=0$ on sequences of other lengths. We write $a$ instead of $\e_a$ in arguments of states; for instance $v(0,f,g)=v(\e_0,\e_f,\e_g)$. The values $\hat c(a_1,\dots,a_k)$ are the Fourier coefficients of the function $w\mapsto c(w)$.

For $\xi\in\Z\setminus\{0\}$ let $\omega_\xi(x)=\int_0^x\e_\xi=(1-\e_\xi(x))/(2\pi i\xi)$ and $A_\xi\chi=-(\chi\,\omega_\xi)'$. For $\eta\in\Z$ put
\[
 (I_\eta v)(\chi_1,\dots,\chi_j)=v(\e_\eta,\chi_1,\dots,\chi_j),\qquad
 (M_\xi v)(\chi_1,\dots,\chi_j)=\sum_{i=1}^jv(\chi_1,\dots,A_\xi\chi_i,\dots,\chi_j),
\]
and $N=I_0$. Here $I_\eta$ inserts a letter on the left, and $M_\xi$ moves all letters. Since
\begin{equation}\label{eq:Ae}
 A_\xi\e_\eta=\frac{\eta\,\e_\eta-(\eta+\xi)\,\e_{\eta+\xi}}{\xi},
\end{equation}
we have
\begin{equation}\label{eq:comm}
 [M_\xi,I_\eta]=\frac{(\eta+\xi)I_{\eta+\xi}-\eta I_\eta}{\xi},\qquad [M_\xi,N]=I_\xi,\qquad M_\xi\hat c=0 .
\end{equation}
The last equation holds because integration by parts in all variables produces no boundary terms: $\omega_\xi(0)=\omega_\xi(1)=0$, and the vector field $\sum_u\omega_\xi(w_u)\partial_u$ is tangent to the walls $w_u=w_v$.

A \emph{list} is a finite, possibly empty sequence $E=((\xi_1,y_1),\dots,(\xi_r,y_r))$ with nonzero integers $\xi_i$ and rational numbers $1>y_1>\dots>y_r>0$. For $0\le y<y_r$ (or $0\le y<1$ if $E=\emptyset$) define the operator
\[
 \Theta_E(y)=e^{(y_r-y)N}U_{\xi_r,y_r}e^{(y_{r-1}-y_r)N}\cdots U_{\xi_1,y_1}e^{(1-y_1)N},\qquad U_{\xi,z}=I_\xi+z^{-1}M_\xi .
\]
The exponential series are finite because $N$ shortens the sequences on which a state is nonzero. Clearly $\Theta_E(y)=e^{-yN}\Theta_E(0)$. If $m_i/n=y_i+O(1/n)$, then \cite[Theorem~3]{upper} says that
\begin{equation}\label{eq:classical}
 n^{r-k}\widehat{F_c}(\xi;P)\longrightarrow(\Theta_E(0)\hat c)(\emptyset)\qquad(n\to\infty).
\end{equation}

\subsection{Limits for adjacent pairs}
We need more information from the proof of~\eqref{eq:classical}. There a permutation is built from right to left. Consider the letters at places $\le m$ and suppose that $j$ of them are marked as the last $j$ letters of an occurrence. The \emph{state function} at the place $m$ is the sum, over all choices of the other $k-j$ positions at places $>m$, of the conditional expectation of the value of $c$ at the pattern times the characters at places $>m$. It is a function of the order $\tau$ of the marked letters and of the numbers $g_0,\dots,g_j$ of unmarked letters in the gaps between them, $\sum g_i=m-j$. The proof expands state functions in the functions
\[
 E_b(g)=\frac{\prod_i(g_i+1)(g_i+2)\cdots(g_i+b_i)}{(m+1)(m+2)\cdots(m+|b|)},\qquad 0\le E_b\le1,
\]
and shows the following. (The normalizing powers of $n$ count one factor $n$ for every freely chosen position and one factor $n^{-1}$ for every character.) Let $\xi$ be fixed, let $r$ places with characters satisfy $m_i\ge\delta n$ for some $\delta>0$, and let $m\le\min m_i-1$.
\begin{itemize}
\item[(S1)] The state functions with $j$ marked letters, multiplied by $n^{r-(k-j)}$, have expansions $\sum_ba_bE_b$ for which $\sum_b|a_b|R^{|b|}$ is bounded for every $R\ge1$, uniformly in $m$. This also holds if some of the limits of $m_i/n$ coincide.
\item[(S2)] If $m_i/n\to y_i$ with distinct limits and $m/n\to y$, then the coefficients converge, with the same weights, to those of the expansion of the function $\psi$ of the marked values $w_1,\dots,w_j$ with $(\Theta_E(y)\hat c)(\chi_1,\dots,\chi_j)=\int\psi\prod\chi_i(w_i)\,dw$. The products $\prod x_i^{b_i}$ of the gap lengths $x_0,\dots,x_j$ of $w$ correspond to $E_b$.
\end{itemize}
Indeed, places without a character are treated by exact formulas that do not change the coefficients or do not depend on $n$, which gives uniformity down to $m=0$, and the estimates at the places with characters use only $m_i\ge\delta n$.

Let $F^{\en}_c$ be the combination of the numbers of occurrences of classical patterns whose last letter is at the last position (place~$1$).

\begin{lemma}\label{lem:orders}
Let $k\ge2$, $c\in\C^{S_k}$, and let $(\xi;P)$ have $r$ places $m_i\ge\delta n$ with fixed frequencies.
\begin{itemize}
\item[(a)] $\widehat{F_c}(\xi;P)=O(n^{k-r})$ and $\widehat{F^{\en}_c}(\xi;P)=O(n^{k-1-r})$.
\item[(b)] If $r\ge1$ and the $m_i/n$ have distinct limits, then $\widehat{F_c^{*}}(\xi;P)=O(n^{k-1-r})$.
\item[(c)] Let $E$ be a list, $0<y<y_r$ $($or $0<y<1$ if $E=\emptyset)$, $m_i/n\to y_i$, $q/n\to y$, and let $f,g$ be nonzero integers. For the places $P'=(m_1,\dots,m_r,q,q-1)$ and the frequencies $\xi'=(\xi_1,\dots,\xi_r,f,g)$ we have
\[
 n^{r+2-k}\,\widehat{F_c^{*}}(\xi';P')\longrightarrow(\Theta_E(y)\hat c)(f,g).
\]
\item[(d)] Let $m_i/n\to y_i$ for a list $E$, $P''=(m_1,\dots,m_r,4,2)$, and $\xi''=(\xi_1,\dots,\xi_r,-2,1)$. Then $n^{r+2-k}\widehat{F_c^{*}}(\xi'';P'')$ converges, and
\[
 n^{r+1-k}\,\widehat{F^{\en}_c}(\xi'';P'')\longrightarrow(\Theta_E(0)\hat c)(h),\qquad h(x)=2x^2-2x+\tfrac13 .
\]
\end{itemize}
\end{lemma}
\begin{proof}
Part (a) follows from (S1): for $F^{\en}$ only $k-1$ positions are free.

For the other parts split $\widehat{F^{*}_c}$ according to the place $M$ of the letter $X$; then $Y$ is at the place $M-1$, and the letters at places below $M-1$ do not belong to the occurrence. So the digits at these places are independent of everything else, and if one of them carries a character with $m\nmid\xi$, the contribution of $M$ is $0$.

(b) If $M>m_r+1$, then $m_r$ is below the pair, and the contribution is $0$ for large $n$. If $M<m_r$, then (S1) with $m=M$ and $j=2$ gives $O(n^{k-2-r})$, and there are at most $n$ such $M$. If $M\in\{m_r,m_r+1\}$, the pair covers $m_r$ and, for large $n$, no other $m_i$. The character at $m_r$ then costs no factor $n^{-1}$, the other $r-1$ characters are at places $>M$, and (S1) gives $O(n^{k-2-(r-1)})$.

(c) For $M\ge q+1$ the place $q-1$ is below the pair, and the contribution is $0$ for large $n$. For $M=q$ the two letters of the pair carry the last two characters. By (S2) with $m=q$ and the $j=2$ marked letters $X$ and $Y$, the contribution is $n^{k-2-r}\bigl((\Theta_E(y)\hat c)(f,g)+o(1)\bigr)$. For $M=q-1$ the character at $q$ costs a factor $n^{-1}$, so the contribution is $O(n^{k-3-r})$. For $M\le q-2$ both characters cost such a factor. By the uniformity in (S1) each contribution is $O(n^{k-4-r})$, and the sum over $M$ is $O(n^{k-3-r})$.

(d) If $M\ge4$, the place $2$ with frequency $1$ is below the pair, and the contribution is $0$. For $M\in\{2,3\}$ there are $k-2$ free positions. The state function at the place $4$, multiplied by the power of $n$ in (S1), converges by (S2), and the remaining steps at the places $\le4$ form a fixed finite computation. This proves the first claim. For $F^{\en}$ there is one marked letter at the place $1$, and terms with further marked letters at places $\le4$ are of lower order. Let $\psi$ be the limit function of the state functions with one marked letter for $y=0$. For one marked letter with $g_0$ smaller and $g_1$ larger letters, $E_b(g)$ is the mean of $x^{b_0}(1-x)^{b_1}$ under the Beta distribution with parameters $g_0+1,g_1+1$. This is the distribution of $U_1$ for independent uniform $U_1,\dots,U_{g_0+g_1+1}$, given that exactly $g_0$ of the others are below $U_1$. So the limit is
\[
 \mathbb E\bigl[\psi(U_1)\,(-1)^{L}(-1)^{L'}\bigr]=\int_0^1\psi(x)h(x)\,dx,\quad
 h(x)=\mathbb E\bigl[(-1)^{L+L'}\,\big|\,U_1=x\bigr],
\]
where $U_1,\dots,U_4$ are the values at the places $1,\dots,4$, $L=|\{i\le3:U_i<U_4\}|$, and $L'=[U_1<U_2]$. The signs are the characters $\e(2L/4)$ and $\e(-L'/2)$. Averaging over $U_3$ and $U_2$ for $U_4=s$ gives
\[
 h(x)=\int_0^x(1-2s)(2x-2s-1)\,ds-\int_x^1(1-2s)(2s-2x-1)\,ds=2x^2-2x+\tfrac13. \qedhere
\]
\end{proof}

\subsection{Balanced data}
A \emph{balanced datum} $D=(E,y,f,g)$ consists of a list $E$, a rational $y$ with $0<y<y_i$ for all $i$ (and $y<1$), nonzero integers $f,g$, and a division of the elements of $E$ into an $X$-group and a $Y$-group, with
\begin{equation}\label{eq:bal}
 \sum_{i\in X\text{-group}}\frac{\xi_i}{\rho_i}+f=0,\qquad \sum_{i\in Y\text{-group}}\frac{\xi_i}{\rho_i}+g=0,\qquad \rho_i=\frac{y_i}y,
\end{equation}
such that the $\rho_i$ of the $X$-group have a common denominator $B$ and those of the $Y$-group a common denominator $B'$ with $\gcd(B,B')=1$. For a state $w$ put $w[D]=(\Theta_E(y)w)(f,g)$, and let
\[
 \mathcal L^{*}_k=\{c\in\C^{S_k}:\hat c[D]=0\text{ for all balanced data }D\}.
\]

\begin{lemma}\label{lem:places}
For every balanced datum there are, for all large $n$, resonant places $(m_1,\dots,m_r,q,q-1)$ as in Lemma~\textup{\ref{lem:orders}(c)}. If $u_n\to\infty$ and $c_n\in H^{*}(k,u_n)$, $k\ge2$, converges to $c$, then $c\in\mathcal L^{*}_k$.
\end{lemma}
\begin{proof}
Choose $q$ with $q\equiv0\pmod B$, $q\equiv1\pmod{B'}$, and $q=yn+O(1)$. Let $m_i=\rho_iq$ in the $X$-group and $m_i=\rho_i(q-1)$ in the $Y$-group. These are integers, and $\sum\xi_i/m_i+f/q+g/(q-1)=0$ by~\eqref{eq:bal}. For the second claim, the functionals $n^{r+2-k}\widehat{F^{*}_{\,\cdot}}(\xi';P')$ on $\C^{S_k}$ converge pointwise, hence uniformly on bounded sets, to $c\mapsto\hat c[D]$, and at $n=u_l$ the functional vanishes at $c_l$ by~\eqref{eq:van}.
\end{proof}

\section{Two low positions}\label{sec:low}
In Sections~\ref{sec:low} to~\ref{sec:merge} we consider the following situation, which contains the case $\hat c$ with $c\in\mathcal L^{*}_k$ ($\beta=0$, $k'=k-1$):
\begin{equation}\label{eq:rb}
 \rho\in\C^{S_k},\ \beta\in\C^{S_{k'}},\ 2\le k'<k,\qquad w=\hat\rho-\hat\beta,\qquad w[D]=0\text{ for all balanced data }D .
\end{equation}

\begin{lemma}\label{lem:low}
Let $w$ be as in~\eqref{eq:rb}, and let $f,g,p,B$ be nonzero integers with $B>1$ and $A=-p/f>1$, $A\ne B$. Let $(l,h)=(p,-gB)$ if $A<B$ and $(l,h)=(-gB,p)$ if $A>B$. Then for every list $E$ and $H=\Theta_E(0)w$
\[
 (M_lM_hH)(f,g)=0\qquad\text{and}\qquad(M_lM_hH)(0,f,g)=0 .
\]
\end{lemma}
\begin{proof}
Let $\sigma=\sum\xi_i/y_i$ and let $t=1/n$ with $n$ large. Put the pair at $y=t$, an element of frequency $-gB$ at $Bt$, and an element of frequency $p$ at $A_tt$ with $A_t=-p/(f+t\sigma)$. Then $A_t\to A$. The $Y$-group consists of the element at $Bt$, whose ratio is the integer $B$, and all other elements form the $X$-group. The equations~\eqref{eq:bal} hold, and the denominator condition holds with $B'=1$. Let $s<r$ be the numbers $B$, $A_t$ in increasing order, so that $l$ is at $st$ and $h$ at $rt$. Then
\begin{align*}
 0&=sr t^2\,w[D]=\Bigl(e^{(s-1)tN}(stI_l+M_l)\,e^{(r-s)tN}(rtI_h+M_h)\,e^{-rtN}H\Bigr)(f,g)\\
 &=(M_lM_hH)(f,g)+t\,(QH)(f,g)+O(t^2),
\end{align*}
where, by $M_lN=NM_l+I_l$ and $M_hN=NM_h+I_h$,
\begin{align*}
 Q&=(s-1)NM_lM_h+(r-s)M_lNM_h-rM_lM_hN+sI_lM_h+rM_lI_h\\
 &=(s-1+r-s-r)NM_lM_h+(r-s-r+s)I_lM_h+(r-r)M_lI_h=-NM_lM_h .
\end{align*}
In particular $Q$ does not depend on $r$ and $s$, one of which varies with $t$. Letting $t\to0$ gives the first claim. Dividing by $t$ and letting $t\to0$ gives the second.
\end{proof}

\section{Removing the elements}\label{sec:free}
Let $C_{i,\xi}=(\ad N)^i(I_\xi)$ for $i\ge0$, $\xi\ne0$, and let $\mathcal A$ be the span of the operators $e^NC_{i_1,\xi_1}\cdots C_{i_j,\xi_j}$ with $j\ge0$.

\begin{lemma}\label{lem:free}
Let $w$ be a linear combination of states $\hat c$, where the $c$ may have different lengths, and let $\varphi$ be a linear functional on states with $\varphi(\Theta_E(0)w)=0$ for all lists $E$.
\begin{itemize}
\item[(a)] $\varphi(Aw)=0$ for all $A\in\mathcal A$.
\item[(b)] If $w=\hat c$ and $\varphi(v)$ depends only on the values of $v$ on sequences of one fixed length, then $\varphi(I_{\eta_1}\cdots I_{\eta_j}w)=0$ for all $j\ge0$ and $\eta\in\Z^j$.
\end{itemize}
\end{lemma}
\begin{proof}
(a) From $(\ad N)^i(M_\xi)=-C_{i-1,\xi}$ for $i\ge1$ we get, for every number $z$,
\begin{equation}\label{eq:conj}
 e^{zN}(zI_\xi+M_\xi)=\Bigl(M_\xi+\sum_{i\ge1}\frac{i}{(i+1)!}z^{i+1}C_{i,\xi}\Bigr)e^{zN}.
\end{equation}
Let $\Phi$ be the set of all functionals $\varphi$ that satisfy the hypothesis. If we append an element $(\xi,z)$ to $E$ with $z$ below the other positions, then $z\,\Theta_{E,(\xi,z)}(0)w=e^{zN}(zI_\xi+M_\xi)e^{-zN}\Theta_E(0)w$. By~\eqref{eq:conj} the value of $\varphi\in\Phi$ at this state is a polynomial in $z$, and it vanishes for infinitely many $z$. So $\varphi\circ M_\xi\in\Phi$ and $\varphi\circ C_{i,\xi}\in\Phi$ for $i\ge1$.

Let $S$ be the space of all states $v$ with $\varphi(e^Nv)=0$ for all $\varphi\in\Phi$. The empty list shows $w\in S$. If $v\in S$, then $C_{i,\xi}v\in S$ for $i\ge1$, because $e^NC_{i,\xi}=\sum_a\frac1{a!}C_{i+a,\xi}e^N$, and $(I_\xi+M_\xi)v\in S$ by~\eqref{eq:conj} with $z=1$. We show that $v=C_{i_1,\xi_1}\cdots C_{i_j,\xi_j}w\in S$ by induction on $(d,j)$ in lexicographic order, where $d=\sum i_a$. Let $j\ge1$ and $v=C_{i_1,\xi_1}v'$, so $v'\in S$ by induction. If $i_1\ge1$, then $v\in S$. If $i_1=0$, then $v=(I_{\xi_1}+M_{\xi_1})v'-M_{\xi_1}v'$, and we have to show $M_{\xi_1}v'\in S$. By~\eqref{eq:comm} and induction on $i$, the commutator $[M_\xi,C_{i,\eta}]$ is a linear combination of $C_{i,\eta}$, of $C_{i,\eta+\xi}$ if $\eta+\xi\ne0$, and of products $C_{a,\cdot}C_{b,\cdot}$ with $a+b=i-1$. As $M_{\xi_1}w=0$, the state $M_{\xi_1}v'$ is a combination of words in which the pair (degree, number of factors) is $(d,j-1)$ or $(d-1,j)$. These are in $S$ by induction.

(b) Let $w=\hat c$ with $c\in\C^{S_k}$. A word $v=C_{i_1,\xi_1}\cdots C_{i_j,\xi_j}w$ is nonzero only on sequences of length $k-d-j$. So only one term $N^r/r!$ of $e^N$ contributes to $\varphi(e^Nv)$, and $\varphi(N^rv)=0$ for this $r$ by (a) and for all other $r$ trivially. Every product of operators $I_\eta$, $\eta\in\Z$, is a linear combination of operators $N^rC_{i_1,\xi_1}\cdots C_{i_j,\xi_j}$, since the factors $N$ can be moved to the left.
\end{proof}

Let $M^{[d]}_\xi$ be the operator that moves only the last $d$ entries, that is, $M_\xi$ with the sum restricted to $i>j-d$. On sequences of length at least $d$ it commutes with all $I_\eta$, and on sequences of length $d$ it agrees with $M_\xi$. We apply Lemma~\ref{lem:free}(a) to the functionals $v\mapsto(M_lM_hv)(f,g)$ and $v\mapsto(M_lM_hv)(0,f,g)$ from Lemma~\ref{lem:low} and obtain
\begin{equation}\label{eq:tail}
 \bigl(A\,M^{[2]}_lM^{[2]}_hw\bigr)(f,g)=0,\qquad \bigl(A\,M^{[3]}_lM^{[3]}_hw\bigr)(0,f,g)=0\qquad(A\in\mathcal A).
\end{equation}

\section{Merged letters}\label{sec:merge}
For $c\in\C^{S_k}$, two letters $v\ne q$, and functions $\theta,\chi_u$ on $[0,1]$ let
\[
 \Delta^{v,q}c(\theta;\chi)=\int\theta(x)\prod_{u\ne v,q}\chi_u(w_u)\,\bigl[c(v\text{ just above }q)-c(v\text{ just below }q)\bigr]\,dx\prod_{u\ne v,q}dw_u,
\]
where both letters $v$ and $q$ have the value $x$. So $\Delta^{v,q}=-\Delta^{q,v}$. For $e\in\{2,3\}$ let $S_e$ be the set of the last $e$ letters, or of all letters if $k<e$; sums over $v\notin S_e$ are then empty. For $a\in\Z$ and $q\in\{X,Y\}$ put
\begin{align*}
 \Lambda_e^ac(\chi)&=\sum_{q'\in S_e}\sum_{v\notin S_e}\Delta^{v,q'}c(\e_a\chi_v\chi_{q'};\chi),&
 P_e^{q,a}c(\chi)&=\sum_{v\notin S_e}\Delta^{v,q}c(\e_a\chi_v;\chi).
\end{align*}
These are functions on sequences of length $k$, and we extend them by $0$ to other lengths. The value of $P^{q,a}_ec$ does not depend on $\chi_q$.

\begin{lemma}\label{lem:osc}
Let the $\chi_i$ be characters $\e_{b_i}$, and let $F$ run through integers with $|F|\to\infty$.
\begin{itemize}
\item[(a)] $2\pi iF\,(M^{[e]}_{a-F}M^{[e]}_F\hat c)(\chi)\to-\Lambda^a_ec(\chi)$.
\item[(b)] If the entry of $q\in\{X,Y\}$ is replaced by $\e_F$, then $\Lambda_e^{a-F}c(\chi)\to P^{q,a}_ec(\chi)$.
\item[(c)] If $k\ge3$ and the entry of the third last letter $W$ is replaced by $\e_F$, then $P^{q,a-F}_2c(\chi)$ tends to the value of $P_2^{q,a}c-P_3^{q,a}c$ with the entry $\e_0$ at $W$.
\end{itemize}
\end{lemma}
\begin{proof}
(a) The left side is $2\pi iF$ times the sum over $q,q'\in S_e$ of the values of $\hat c$ at the sequences in which first $A_{a-F}$ is applied to the entry of $q$ and then $A_F$ to the entry of $q'$. Integration by parts in one variable shows, as in \cite[proof of Lemma~7]{upper}, that the terms with $q\ne q'$ tend to $\Delta^{q',q}c(\e_a\chi_q\chi_{q'};\chi)$ and those with $q=q'$ to $-\sum_{v\ne q}\Delta^{v,q}c(\e_a\chi_v\chi_q;\chi)$, where $v$ runs over all other letters. By antisymmetry all terms with both letters in $S_e$ cancel in the sum.

(b) and (c) If the letter with the frequency $F$ is one of the two merged letters, the factors $\e_F$ and $\e_{a-F}$ have the product $\e_a$. Otherwise the integrand contains $\e_F$ and $\e_{a-F}$ in two different variables, and the integral tends to $0$ by the Riemann--Lebesgue lemma. In (b) the terms with $q'=q$ remain. In (c) the term $v=W$ remains, and it is the difference of the sums for $e=2$ and $e=3$.
\end{proof}

\begin{proposition}\label{prop:merge}
Let $\rho,\beta$ be as in~\eqref{eq:rb}, and let $c\in\{\rho,\beta\}$. Let $\{q,q'\}=\{X,Y\}$. Then
\[
 \sum_{v\ne X,Y}\Delta^{v,q}c(\e_a\chi_v;\chi)=0
\]
for all $a\in\Z$ and all characters $\chi_u=\e_{b_u}$ with $b_{q'}\ne0$.
\end{proposition}
\begin{proof}
Let $f,g$ be nonzero integers with $fg<0$ and $|f|\ne|g|$. For large $B$ let $p=a+gB$. Then $-p/f=(-g/f)B-a/f$, which is larger than $1$, smaller than $B$ if $|g|<|f|$, and larger than $B$ if $|g|>|f|$. So Lemma~\ref{lem:low} applies with $\{l,h\}=\{a+gB,-gB\}$, in particular $l+h=a$ and $|h|\to\infty$. On states that vanish on all sequences longer than $k$, every $A\in\mathcal A$ acts as a finite combination of products of the $I_\eta$, so limits can be taken term by term. We multiply~\eqref{eq:tail} by $2\pi ih$, let $B\to\infty$, and use Lemma~\ref{lem:osc}(a). This gives
\[
 \bigl(A(\Lambda_2^a\rho-\Lambda_2^a\beta)\bigr)(f,g)=0,\qquad\bigl(A(\Lambda_3^a\rho-\Lambda_3^a\beta)\bigr)(0,f,g)=0 .
\]
Now fix the frequency $b\ne0$ of the letter $q'$, let the frequency $F=-b(j+2)$, $j\to\infty$, of the letter $q$ tend to infinity, and replace $a$ by $a-F$. The conditions on $f,g$ hold, and Lemma~\ref{lem:osc}(b) gives
\begin{equation}\label{eq:two}
 \bigl(A(P_2^{q,a}\rho-P_2^{q,a}\beta)\bigr)(\pi)=0,\qquad\bigl(A(P_3^{q,a}\rho-P_3^{q,a}\beta)\bigr)(0,\pi)=0\qquad(A\in\mathcal A,\ a\in\Z),
\end{equation}
where $\pi$ is the sequence of length $2$ with the frequency $b$ at $q'$ and $0$ at $q$.

We have to separate $\rho$ and $\beta$. Let $F\ne0$. Since $I_Fe^N=e^N\sum_i\frac{(-1)^i}{i!}C_{i,F}$, we have $I_FA\in\mathcal A$. The first equation of~\eqref{eq:two} for $I_FA$ and $a-F$ says that $A(P_2^{q,a-F}\rho-P_2^{q,a-F}\beta)$ vanishes at $(F,\pi)$. As $A$ inserts letters with fixed frequencies on the left, $F$ is always the frequency of the letter $W$. Let $F\to\infty$. By Lemma~\ref{lem:osc}(c), $A\bigl((P_2^{q,a}-P_3^{q,a})\rho-(P_2^{q,a}-P_3^{q,a})\beta\bigr)$ vanishes at $(0,\pi)$; if $k'=2$, all terms with $\beta$ are $0$. Adding the second equation of~\eqref{eq:two} we get
\begin{equation}\label{eq:N}
 (NAP_2^{q,a}\rho)(\pi)=(NAP_2^{q,a}\beta)(\pi).
\end{equation}
Let $A=e^NC$ with $C=C_{i_1,\xi_1}\cdots C_{i_j,\xi_j}$, and let $l_C=\sum_a(i_a+1)$. The function $CP_2^{q,a}\rho$ is nonzero only at length $m=k-l_C$. For a function $u$ that lives at length $m$ we have $(Ne^Nu)(\pi)=(m-2)(e^Nu)(\pi)$, since both sides are multiples of $(N^{m-2}u)(\pi)$, with the factors $1/(m-3)!$ and $1/(m-2)!$ if $m\ge3$, and both are $0$ if $m\le2$. So~\eqref{eq:N} reads
\[
 (k-l_C-2)\,x=(k'-l_C-2)\,x',\qquad x=(AP_2^{q,a}\rho)(\pi),\quad x'=(AP_2^{q,a}\beta)(\pi).
\]
By~\eqref{eq:two} $x=x'$, and $k\ne k'$ gives $x=x'=0$. As in the proof of Lemma~\ref{lem:free}(b) it follows that $P_2^{q,a}\rho$ and $P_2^{q,a}\beta$, after any product of operators $I_\eta$, vanish at $\pi$. These are the values at all sequences of characters that end with $\pi$.
\end{proof}

\section{The shape of the limits}\label{sec:shape}
\subsection{Jumps}
Let $c\in\C^{S_k}$ and $q\in\{X,Y\}$. For a letter $v\ne q$ and distinct values $w_u$, $u\ne q$, let $J^q_v(w)=c(q\text{ just above }v)-c(q\text{ just below }v)$. This is the change of $c$ when the letter $q$ moves upwards across $v$.

\begin{lemma}\label{lem:jump}
Suppose that the conclusion of Proposition~\textup{\ref{prop:merge}} holds for $c\in\C^{S_k}$, $k\ge2$. Let $\{q,q'\}=\{X,Y\}$ and $v\ne X,Y$. Then $J^q_v$ depends only on the order of the letters other than $X$ and $Y$.
\end{lemma}
\begin{proof}
Take $a=1$. The conclusion says that the function $K(w)=\sum_{v\ne X,Y}J^q_v(w)\,\e_1(w_v)$ of the variables $w_u$, $u\ne q$, has integral $0$ against all products of characters with a nonzero frequency at $q'$. So all Fourier coefficients of $K-\int_0^1K\,dw_{q'}$ are $0$, and $K$ does not depend on $w_{q'}$ almost everywhere. For almost all $(w_u)_{u\ne X,Y}$, $y$, $y'$ this gives $\sum_v\bigl(J_v^q(w,y)-J_v^q(w,y')\bigr)\e_1(w_v)=0$. On an open set on which the orders of $(w,y)$ and $(w,y')$ are fixed the coefficients are constant. Vary $w_v$ for a single $v$: as $\e_1$ is not constant on any interval, the coefficient of $\e_1(w_v)$ is $0$.
\end{proof}

We say that $c\in\C^{S_k}$ \emph{splits} if there are functions $\lambda,R_0,L_0$ on $S_k$ with $c=\lambda\varkappa+R_0+L_0$, where $R_0$ does not depend on $X$, $L_0$ does not depend on $Y$, and $\lambda$ depends only on the order of the letters other than $X$ and $Y$. Here $\varkappa=[Y<X]$.

\begin{lemma}\label{lem:split}
If $c$ satisfies the conclusion of Proposition~\textup{\ref{prop:merge}}, then $c$ splits.
\end{lemma}
\begin{proof}
Let $u$ be the order of the letters other than $X,Y$. Fix these letters and $Y$, and let $X$ move upwards from the lowest value to its value. This gives
\[
 c=c(X\text{ lowest})+\sum_{v\ne X,Y}[v<X]\,J^X_v(u)+[Y<X]\,J^X_Y .
\]
The first term does not depend on $X$, and the second does not depend on $Y$. It remains to show that $J_Y^X$ depends only on $u$. It is the difference of $c$ at two words in which $X$ and $Y$ have adjacent values, $X$ above $Y$ in the first and below $Y$ in the second. Move the two letters together across a letter $v$. In both words $c$ changes by $J^X_v(u)+J^Y_v(u)$, by Lemma~\ref{lem:jump}, whichever of the two letters crosses $v$ first. So the difference is the same for all values of $Y$.
\end{proof}

\subsection{The coefficient of the comparison is constant}
\begin{lemma}\label{lem:last}
Let $c\in\C^{S_m}$, $m\ge1$, and let $G$ be a continuously differentiable function on $[0,1]$ with $G(0)=G(1)$ that is not constant on any interval. If $\hat c(\e_{b_1},\dots,\e_{b_{m-1}},G')=0$ for all $b\in\Z^{m-1}$, then $c$ does not depend on its last letter.
\end{lemma}
\begin{proof}
For fixed values of the other letters $v$ let $J_v$ be the change of $c$ when the last letter moves upwards across $v$. Integration over the last letter gives $\int_0^1c\,G'=\sum_vJ_v\cdot(G(1)-G(w_v))$ plus the value of $c$ for the lowest position times $G(1)-G(0)=0$. All Fourier coefficients of the function $\sum_vJ_v\,(G(1)-G(w_v))$ are $0$, so it is $0$ almost everywhere, and as in the proof of Lemma~\ref{lem:jump} all $J_v$ are $0$.
\end{proof}

\begin{lemma}\label{lem:rel}
\begin{itemize}
\item[(a)] Let $v,v'$ be states with $b\,v(\chi,\e_b,\e_{b'})=[b+b'=0]\,v'(\chi)$ for all sequences $\chi$ and all nonzero integers $b,b'$. Then $I_\eta v,I_\eta v'$ and $M_\xi v,M_\xi v'$ have the same property.
\item[(b)] The same holds for the property $v(\chi,\e_b)=[b=0]\,v'(\chi)$ for all $\chi$ and all $b\in\Z$.
\end{itemize}
\end{lemma}
\begin{proof}
For $I_\eta$ this is clear. For $M_\xi$ we have to show that the motions of the last two letters, or of the last letter, contribute $0$. By~\eqref{eq:Ae}, in (a) this contribution to $(M_\xi v)(\chi,\e_b,\e_{b'})$ is $1/\xi$ times
\[
 (b+b')\,v(\chi,\e_b,\e_{b'})-(b+\xi)\,v(\chi,\e_{b+\xi},\e_{b'})-(b'+\xi)\,v(\chi,\e_b,\e_{b'+\xi}).
\]
The first term is $0$. If $b+b'+\xi\ne0$, the other two are $0$. If $b+b'+\xi=0$, then $b+\xi=-b'\ne0$ and $b'+\xi=-b\ne0$, and they are $-v'(\chi)$ and $-(b'+\xi)v'(\chi)/b=v'(\chi)$. In (b) the contribution is $\frac1\xi\bigl(b\,v(\chi,\e_b)-(b+\xi)v(\chi,\e_{b+\xi})\bigr)=0$.
\end{proof}

\begin{proposition}\label{prop:shape}
Let $k\ge3$ and $c\in\mathcal L^{*}_k$. Then there are a number $t$ and functions $\beta,\beta'\in\C^{S_{k-1}}$ with
\begin{equation}\label{eq:shape}
 c=t\varkappa+R\beta+L\beta',
\end{equation}
where $(R\beta)(\alpha)$ is the value of $\beta$ at the pattern of $\alpha$ without the letter $X$, and $(L\beta')(\alpha)$ is the value of $\beta'$ at the pattern of $\alpha$ without the letter $Y$.
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:merge} with $\rho=c$, $\beta=0$ and Lemma~\ref{lem:split}, $c$ splits. Let $\lambda\in\C^{S_m}$, $m=k-2$, be its coefficient function. We have to show that $\lambda$ is constant. Let $v=\frac1{2\pi i}\hat\lambda$. For nonzero $b,b'$ the terms $R_0$ and $L_0$ do not contribute to $\hat c(\chi,\e_b,\e_{b'})$, and
\[
 \int_0^1\!\!\int_0^1[x>y]\,\e_b(x)\e_{b'}(y)\,dx\,dy=-\int_0^1\omega_b(y)\e_{b'}(y)\,dy=\frac{[b+b'=0]}{2\pi ib}.
\]
So $\hat c$ and $v$ have the property in Lemma~\ref{lem:rel}(a).

\emph{Step 1.} Let $E$ be a list with $\sum\xi_i/y_i=0$ whose last (lowest) element $(p,z)$ satisfies $k!\mid p$. We claim that
\begin{equation}\label{eq:zeros}
 (\Theta_E(0)v)(\underbrace{0,\dots,0}_{i})=0\qquad(0\le i\le m).
\end{equation}
Let $2\le s\le k$. Put $y=z/s$, $f=p/s$, $g=-f$, let $(p,z)$ be the $Y$-group and all other elements the $X$-group. The ratio in the $Y$-group is the integer $s$, and $p/s+g=0$. The sum over the $X$-group in~\eqref{eq:bal} is $y\cdot(-p/z)=-f$. So this is a balanced datum, and by Lemma~\ref{lem:rel}(a) $0=f\cdot(\Theta_E(y)\hat c)(f,-f)=(\Theta_E(y)v)(\emptyset)$. Since $\Theta_E(y)=e^{-yN}\Theta_E(0)$, this is
\[
 \sum_{i=0}^m\frac{(-z/s)^i}{i!}\,(\Theta_E(0)v)(\underbrace{0,\dots,0}_i)=0\qquad(s=2,\dots,k).
\]
A polynomial of degree at most $m=k-2$ with $k-1$ different zeros is $0$, which gives~\eqref{eq:zeros}.

\emph{Step 2.} Let $E$ be any list and $H=\Theta_E(0)v$. Let $a>0$ be an integer, $l=-k!$, $h=a+k!$. Append to $E$ two elements $(h,r_nt)$ and $(l,t)$ with $t=1/n$ and $r_n$ such that the condition $\sum\xi_i/y_i=0$ holds. Then $r_n\to-h/l>1$. By~\eqref{eq:zeros} for $i=1$, and as in the proof of Lemma~\ref{lem:low}, the leading term for $t\to0$ gives $(M_lM_hH)(0)=0$. By~\eqref{eq:Ae} $(M_\xi u)(\e_b)=(b\,u(\e_b)-(b+\xi)u(\e_{b+\xi}))/\xi$, so this means $l\,H(\e_l)=a\,H(\e_a)$. The left side does not depend on $a$, so $H(\e_1)=2H(\e_2)$. By Lemma~\ref{lem:free}(b)
\[
 \hat\lambda(\e_{b_1},\dots,\e_{b_{m-1}},2\e_2-\e_1)=0\qquad(b\in\Z^{m-1}).
\]
As $2\e_2-\e_1$ is a multiple of the derivative of $\e_2-\e_1$, Lemma~\ref{lem:last} shows that $\lambda$ does not depend on its last letter.

\emph{Step 3.} Let $\bar\lambda\in\C^{S_{m-1}}$ be $\lambda$ without its last letter, and $\bar v=\frac1{2\pi i}\hat{\bar\lambda}$. Then $v,\bar v$ have the property in Lemma~\ref{lem:rel}(b), so~\eqref{eq:zeros} holds for $\bar v$ and $0\le i\le m-1$. If $m-1\ge1$, Step~2 applies to $\bar\lambda$. After $m$ steps $\lambda$ is constant.
\end{proof}

\section{The classical part}\label{sec:first}
From here on let $k\ge3$ and $K=k-1$. Let
\[
 \mathcal L_K=\Bigl\{\gamma\in\C^{S_K}:(\Theta_E(0)\hat\gamma)(\emptyset)=0\text{ for all lists }E\ne\emptyset\text{ with }\sum\xi_i/y_i=0\Bigr\}.
\]
This is the limit space of~\cite{upper}. We use the following facts.
\begin{itemize}
\item[(U1)] Every $\gamma\in\mathcal L_K$ satisfies the swap condition (see Section~\ref{sec:swap}) \cite[Proposition~5]{upper}.
\item[(U2)] $\dim H(K,n)=\dim\mathcal L_K$ for all large $n$ \cite[Theorem~1, Propositions~4 and~13]{upper}.
\end{itemize}
Limits of elements of $H(K,n)$ are in $\mathcal L_K$, by~\eqref{eq:classical} as in Lemma~\ref{lem:places}. So (U2) and Lemma~\ref{lem:compact} show that every $\gamma\in\mathcal L_K$ is the limit of a sequence $\gamma_n\in H(K,n)$.

\begin{lemma}\label{lem:counts}
For $\beta\in\C^{S_K}$ we have $F^{*}_{R\beta}=F_\beta-F^{*}_\beta$ and $F^{*}_{L\beta}=F_\beta-F^{\en}_\beta$. The statistic $F^{*}_\varkappa$ is homomesic.
\end{lemma}
\begin{proof}
An occurrence for $F^{*}$ at $p_0<\dots<p_{k-1}$ is determined by the positions without $p_{k-2}=p_{k-1}-1$. These are all $K$-tuples of positions whose last two members are not adjacent. It is also determined by the positions without $p_{k-1}=p_{k-2}+1$. These are all $K$-tuples whose last member is not the last position. The last claim is \cite[Theorem~2]{adj}.
\end{proof}

In the rest of this section and in the next one let $u_n\to\infty$ and $c_n\in H^{*}(k,u_n)$ with $c_n\to c$. By Lemma~\ref{lem:places} and Proposition~\ref{prop:shape} we can write $c=t\varkappa+R\beta+L\beta'$. For resonant $(\xi;P)$, \eqref{eq:van} and Lemma~\ref{lem:counts} give
\begin{equation}\label{eq:parts}
 \widehat{F^{*}_{c}}(\xi;P)=\widehat{F_{\beta+\beta'}}(\xi;P)-\widehat{F^{*}_\beta}(\xi;P)-\widehat{F^{\en}_{\beta'}}(\xi;P).
\end{equation}

\begin{proposition}\label{prop:sum}
$\beta+\beta'\in\mathcal L_K$.
\end{proposition}
\begin{proof}
Let $E\ne\emptyset$ be a list with $r$ elements and $\sum\xi_i/y_i=0$. Choose places $m_i=y_in+O(1)$ with $\sum\xi_i/m_i=0$, as multiples of a common number. By Lemma~\ref{lem:orders}(b) the functionals $\nu_n=n^{r-K}\widehat{F^{*}_{\,\cdot}}(\xi;P)$ on $\C^{S_k}$ are bounded, and $\nu_{u_n}(c_n)=0$. So $\nu_{u_n}(c)=\nu_{u_n}(c-c_n)\to0$. On the right side of~\eqref{eq:parts}, multiplied by $n^{r-K}$, the last two terms are $O(1/n)$ by Lemma~\ref{lem:orders}, and the first tends to the value for $\gamma=\beta+\beta'$ in the definition of $\mathcal L_K$ by~\eqref{eq:classical}. So this value is $0$.
\end{proof}

\begin{proposition}\label{prop:edge}
$\beta'$ does not depend on its last letter. Hence $L\beta'=R\beta'$ and $c=t\varkappa+R\gamma$ with $\gamma=\beta+\beta'\in\mathcal L_K$.
\end{proposition}
\begin{proof}
Let $E$ be a list with $r$ elements, possibly empty, and $\sum\xi_i/y_i=0$. Take places $m_i$ as in the last proof and add the places $4$ and $2$ with the frequencies $-2$ and $1$. Since $-2/4+1/2=0$ and $2\nmid1$, this is resonant. We use Lemma~\ref{lem:orders} for $(\xi'';P'')$, and the bound $\widehat{F_\gamma}(\xi'';P'')=O(n^{K-1-r})$, which holds because only occurrences whose last letter is at a place $\le2$ contribute: they have $K-1$ free positions, and $r$ of the characters are at places $\ge\delta n$. By Lemma~\ref{lem:orders}(d) the functionals $\nu_n=n^{r+2-k}\widehat{F^{*}_{\,\cdot}}(\xi'';P'')$ are bounded, and again $\nu_{u_n}(c)\to0$. We multiply~\eqref{eq:parts} by $n^{r+1-K}=n^{r+2-k}$.

By Proposition~\ref{prop:sum} there are $\gamma_n\in H(K,n)$ with $\gamma_n\to\gamma$. So $n^{r+1-K}\widehat{F_\gamma}=n^{r+1-K}\widehat{F_{\gamma-\gamma_n}}\to0$. The term with $F^{*}_\beta$ is $O(1/n)$ by Lemma~\ref{lem:orders}(d) for $K$ instead of $k$. The remaining term tends to $-(\Theta_E(0)\hat\beta')(h)$ along the sequence $u_n$. Therefore
\begin{equation}\label{eq:edge}
 (\Theta_E(0)\hat\beta')(h)=0\quad\text{for all lists $E$ with }\sum\xi_i/y_i=0 .
\end{equation}
Now let $E$ be any list and $H=\Theta_E(0)\hat\beta'$. Append two elements $(2,r_nt)$ and $(-1,t)$ with $t=1/n$, $r_n\to2$, such that~\eqref{eq:edge} applies. The leading term for $t\to0$ is $(M_{-1}M_2H)(h)=0$, that is, $H(A_2A_{-1}h)=0$. We apply Lemma~\ref{lem:free}(b) to the functional $v\mapsto v(h^{*})$ with $h^{*}=A_2A_{-1}h$ and obtain
\[
 \hat\beta'(\e_{b_1},\dots,\e_{b_{K-1}},h^{*})=0\qquad(b\in\Z^{K-1}).
\]
We have $h^{*}=-G'$ with $G=\omega_2\cdot A_{-1}h$, and $G(0)=G(1)=0$. The function $G$ is analytic. If it were constant on an interval, it would be $0$ on $[0,1]$, so $A_{-1}h=-(h\,\omega_{-1})'$ would be $0$, and $h\,\omega_{-1}$ would be constant, hence $0$ because $\omega_{-1}(0)=0$. This is false. By Lemma~\ref{lem:last} $\beta'$ does not depend on its last letter.

The last letter of $\beta'$ in $L\beta'$ is $X$, and in $R\beta'$ it is $Y$. As $\beta'$ ignores it, $L\beta'=R\beta'$.
\end{proof}

\section{The second-order condition}\label{sec:second}
\begin{lemma}\label{lem:second}
Let $V$ be a finite-dimensional complex vector space, $\mathcal E$ a set, and for $D\in\mathcal E$ let $\nu_{n,D}$ be linear functionals on $V$ that converge to $\nu_D$. Suppose that $n\,\nu_{n,D}(v)$ is bounded in $n$ for every $D$ and every $v\in V_0=\bigcap_D\ker\nu_D$. Let $u_n\to\infty$, $c_n\to c$, and $\nu_{u_n,D}(c_n)=0$ for every $D$ and all $n\ge n(D)$. Let $w_n\to c$ be such that the limit $\mu_D=\lim n\,\nu_{n,D}(w_n)$ exists for every $D$. Then there is a $\rho\in V$ with $\nu_D(\rho)=-\mu_D$ for all $D\in\mathcal E$.
\end{lemma}
\begin{proof}
Let $V=V_0\oplus V_1$ and $c_n-w_{u_n}=x_n+z_n$ with $x_n\in V_0$, $z_n\in V_1$; both tend to $0$. The functionals $u_n\nu_{u_n,D}$ are bounded on $V_0$, so $u_n\nu_{u_n,D}(x_n)\to0$. Hence $\nu_{u_n,D}(u_nz_n)\to-\mu_D$ for every $D$. Choose $D_1,\dots,D_d$ such that the restrictions of $\nu_{D_1},\dots,\nu_{D_d}$ are a basis of the dual space of $V_1$. For large $n$ the restrictions of $\nu_{u_n,D_i}$ are close to this basis, so $u_nz_n$ converges to some $\rho\in V_1$, and $\nu_D(\rho)=-\mu_D$ for all $D$.
\end{proof}

\begin{proposition}\label{prop:second}
The function $\gamma$ in Proposition~\textup{\ref{prop:edge}} splits.
\end{proposition}
\begin{proof}
Let $\mathcal E$ be the set of balanced data, and for $D\in\mathcal E$ with $r$ elements let $\nu_{n,D}=n^{r+2-k}\widehat{F^{*}_{\,\cdot}}(\xi';P')$ on $V=\C^{S_k}$, with the resonant places of Lemma~\ref{lem:places}. By Lemma~\ref{lem:orders}(c) $\nu_D(v)=\hat v[D]$, so $V_0=\mathcal L^{*}_k$. We check the hypotheses of Lemma~\ref{lem:second}.

Let $v\in V_0$. By Proposition~\ref{prop:shape} $v=t'\varkappa+R\beta_1+L\beta_2$, and~\eqref{eq:parts} holds for $v$. There are $r+2$ characters. By Lemma~\ref{lem:orders}(a),(c), for $K$ letters, the terms on the right side are $O(n^{K-r-2})$, $O(n^{K-r-2})$, and $O(n^{K-r-3})$. So $n\,\nu_{n,D}(v)=O(n^{r+3-k+K-r-2})=O(1)$.

By~\eqref{eq:van} $\nu_{u_n,D}(c_n)=0$ for large $n$. Let $\gamma_n\in H(K,n)$ with $\gamma_n\to\gamma$, and let $w_n=t\varkappa+R\gamma_n$. Then $w_n\to c$. Since $\widehat{F_{\gamma_n}}(\xi';P')=0$, \eqref{eq:parts} and Lemma~\ref{lem:orders}(c) for $K$ give
\[
 n\,\nu_{n,D}(w_n)=-n^{r+3-k}\,\widehat{F^{*}_{\gamma_n}}(\xi';P')=-n^{r+2-K}\,\widehat{F^{*}_{\gamma_n}}(\xi';P')\longrightarrow-\hat\gamma[D].
\]
So there is a $\rho\in\C^{S_k}$ with $\hat\rho[D]=\hat\gamma[D]$ for all balanced data $D$. Hence~\eqref{eq:rb} holds with $\beta=\gamma$ and $k'=K$. By Proposition~\ref{prop:merge} and Lemma~\ref{lem:split}, $\gamma$ splits.
\end{proof}

\section{The swap condition}\label{sec:swap}
Let $K\ge2$ and $\gamma\in\C^{S_K}$. Let $u$ be a word of $K-1$ distinct numbers, $i$ one of its letters, and $j$ a place to the right of $i$. Insert a new letter at $j$ whose value is next to that of $i$, and let $d_{i,j}(u)$ be the value of $\gamma$ for the new letter just below $i$ minus the value for the new letter just above $i$. The \emph{swap condition} of~\cite{upper} says that $d_{i,j}(u)=d_i(u)$ does not depend on $j$. For $0\le i\le K-2$ let $\delta_i(\alpha)=|\{s>i:\alpha_s<\alpha_i\}|$.

\begin{proposition}\label{prop:digits}
If $\gamma\in\C^{S_K}$ satisfies the swap condition and splits, then $\gamma$ is a linear combination of $1,\delta_0,\dots,\delta_{K-2}$.
\end{proposition}
\begin{proof}
We show that $d_i(u)$ does not depend on $u$. For $K=2$ this is clear. Let $K\ge3$. An \emph{exchange} is the exchange of two letters of a word with adjacent values.

(1) \emph{If $i$ is not the last letter of $u$, then $d_i(u)$ does not depend on the last letter of $u$.} Insert the new letter at the end. Then the last letter of $u$ is $X$ and the new letter is $Y$. In $\gamma=\lambda\varkappa+R_0+L_0$ the term $L_0$ does not depend on $Y$, and $\lambda\varkappa$ is the same for both values of $Y$, because $X$ does not lie between them. The difference of $R_0$ does not depend on $X$.

(2) \emph{$d_i(u)$ does not change under an exchange of two letters $p<q$ of $u$ that are both different from $i$.} Insert the new letter $Y$ at the end. It does not lie between $p$ and $q$. For a fixed value of $Y$ the exchange changes $\gamma$ by $\pm d_p(u')$, where $u'$ is the word without $q$, with $Y$ as its last letter; so $p$ is not the last letter of $u'$. By (1) $d_p(u')$ is the same for both values of $Y$.

(3) Let $\alpha$ be a word with $K$ letters, and let $i<q<s$ be three of its letters, from left to right, whose values are consecutive numbers. The six orders of these three values form a hexagon in which neighbours differ by an exchange. The sum of the differences of $\gamma$ around the hexagon is $0$. Let $u$ be the word without $s$ and $v$ the word without $q$. Write $u^{>},u^{<}$ for the word $u$ with $i$ above or below $q$, and $v^{>},v^{<}$ for $v$ with $i$ above or below $s$. The six differences give
\begin{equation}\label{eq:hex}
 d_i(u^{>})+d_q(u^{>})+d_i(v^{<})=d_i(u^{<})+d_q(u^{<})+d_i(v^{>}).
\end{equation}

(4) If $s$ is the last letter of $\alpha$, then it is the last letter of $v$, and $i$ is not, so $d_i(v^{<})=d_i(v^{>})$ by (1). So \emph{$d_i+d_q$ does not change under an exchange of $i$ and $q$}, for all $u$ and all $i<q$ with adjacent values.

(5) By (4) and~\eqref{eq:hex} $d_i(v^{<})=d_i(v^{>})$ for all $i<q<s$. Every word $v$ with $K-1$ letters and two letters $i<s$ with adjacent values arises in this way: insert a letter $q$ between them, with a value just above both. So $d_i$ does not change under an exchange of $i$ with a letter to its right.

(6) Let $p<i$ have adjacent values. By (4) $d_p+d_i$ does not change under their exchange, and by (5) $d_p$ does not. So $d_i$ does not change.

By (2), (5), and (6) $d_i(u)$ is a constant $\nu_i$. This includes the case that $i$ is the last letter of $u$, where (5) is empty. An exchange of two letters $p<q$ in a word $\alpha\in S_K$ changes $\delta_p$ by $1$ and no other $\delta_i$, and it changes $\gamma$ by $\nu_p$ with the same sign. So $\gamma-\sum_i\nu_i\delta_i$ does not change under exchanges, and it is constant.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:limits}}]
By Proposition~\ref{prop:edge} $c=t\varkappa+R\gamma$ with $\gamma\in\mathcal L_K$. By (U1) and Propositions~\ref{prop:second} and~\ref{prop:digits}, $\gamma$ is a combination of $1,\delta_0,\dots,\delta_{K-2}$. Finally $R1=1$ and $R\delta_i=\delta^{*}_i$ for $0\le i\le K-2=k-3$.
\end{proof}

\paragraph{Remark.} Theorem~\ref{thm:main}, Theorem~\ref{thm:limits}, and Lemma~\ref{lem:compact} show that $\dim\mathcal D_k=k$ and that $\mathcal D_k$ is exactly the set of limits. This agrees with the explicit elements in \cite[(2)]{adj}: for $n\to\infty$ the function $c_e$ tends to $\sum_i\binom ie\delta^{*}_i$.

\section{Formalization}\label{sec:formal}
Theorem~\ref{thm:main} is formalized in Lean~4~\cite{lean} (\texttt{v4.36.0}) with Mathlib~\cite{mathlib} (tag \texttt{v4.36.0}), in \url{https://github.com/wray-lee/oeis-conjectures-lean} (commit \nolinkurl{048d90266303d448526946446d5fd32487d4d5cd}):
\begin{verbatim}
theorem finrank_homSpaceV_eventually {k : Nat} (hk : 3 <= k) :
    exists n0, forall n >= n0,
      finrank Q (LehmerAdj.homSpaceV (LehmerAdj.lastAdj k) n) = k
\end{verbatim}
(symbols transcribed to ASCII; \texttt{Q} stands for the rational numbers). Here \texttt{homSpaceV adj n} is the space of rational vectors $c$, indexed by $S_k$, for which the combination of the vincular pattern counts with adjacency conditions \texttt{adj} has the same average on all orbits of $T$ on $S_n$, and \texttt{lastAdj k} requires exactly the last two letters to be adjacent. The formal proof includes the results of~\cite{upper} and~\cite{adj} that are used here. The main files in the directory \path{Proofs} are:
\begin{itemize}\raggedright
\item \path{LehmerPin_Count.lean}, \path{LehmerPin_First.lean}, \path{LehmerPin_Join.lean}: Lemmas~\ref{lem:orders}(c) and~\ref{lem:places} (\texttt{pin\_first}, \texttt{exists\_lam}).
\item \path{LehmerPin_Tail.lean}, \path{LehmerPin_Free.lean}, \path{LehmerPin_Merge.lean}: Lemmas~\ref{lem:low} and~\ref{lem:free} and Proposition~\ref{prop:merge} (\texttt{lowZero\_x}, \texttt{free\_words}, \texttt{mrg\_zero}).
\item \path{LehmerPin_Cham.lean}, \path{LehmerPin_Const.lean}, \path{LehmerPin_Decomp.lean}: Lemmas~\ref{lem:jump} and~\ref{lem:last} and Proposition~\ref{prop:shape} (\texttt{jump\_indep}, \texttt{last\_indep}, \texttt{exists\_decomp}).
\item \path{LehmerPin_Ident.lean}, \path{LehmerPin_Coef.lean}, \path{LehmerPin_Order.lean}: Lemmas~\ref{lem:counts} and~\ref{lem:orders} and Proposition~\ref{prop:sum} (\texttt{count\_delR}, \texttt{count\_delL}, \texttt{sum\_mem\_limSpace}).
\item \path{LehmerPert.lean}, \path{LehmerLast.lean}: Lemma~\ref{lem:second} and Proposition~\ref{prop:digits} (\texttt{exists\_second\_order}, \texttt{mem\_span\_digits}).
\item \path{LehmerPin_Final.lean}: Propositions~\ref{prop:edge} and~\ref{prop:second}, Theorem~\ref{thm:limits} (\texttt{Ll\_eq\_Rl}, \texttt{split\_of\_limit}, \texttt{limit\_mem}), and Theorem~\ref{thm:main}. The formal version of ``splits'' (\texttt{Split}) is slightly weaker than the one in Section~\ref{sec:shape}, because it allows $\lambda$ to depend on $X$ as well. This is enough for the proof of Proposition~\ref{prop:digits}.
\item \path{Check/LehmerPin.lean}: the axiom check.
\end{itemize}
\texttt{\#print axioms} reports only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, \texttt{native\_decide}, or custom axiom.

A search on 25 December 2026 (arXiv, Zenodo, GitHub, and the web) found no earlier work on this dimension other than the notes cited here.

\section{Open questions}
For which $n$ does $\dim H^{*}(k,n)=k$ begin to hold? The computations in~\cite{adj} suggest that $n\ge2k$ is enough for $3\le k\le7$, but they cover only some values of $n$. What is the dimension for other adjacency conditions, for instance if a different pair of neighbouring letters must be adjacent? The present proof uses that the pair is at the end, so that the digits to the right of the pair are independent of the occurrence.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}